\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{thm}{Theorem}
\newcommand{\Z}{\mathbb Z}
\newcommand{\FP}{\mathrm{FP}}
\title{Semilinear realization of BNSR exceptions in all finite-index subgroups}
\author{requirebuzz}
\date{}
\begin{document}
\maketitle
\begin{abstract}
For a lattice \(D=\Z^d\), \(d\ge2\), we prescribe semilinear sets of rational exceptional directions together with the first degree at which each exception appears. The same prescription holds simultaneously for the homotopical and homological Bieri--Neumann--Strebel--Renz invariants of every finite-index subgroup. The kernel of the split map onto \(D\) is perfect and has no nontrivial finite quotient. We also determine the finiteness lengths of the inverse images of arbitrary sublattices.
\end{abstract}

\section{Statement}
Write \(D^*=\operatorname{Hom}(D,\Z)\).
A semilinear set is a finite union of sets of the form
\(p_0+\sum_{i=1}^s\Z_{\ge0}p_i\).
For a nonzero real character, square brackets denote its ray modulo positive scaling.
\begin{thm}\label{main}
Let \(\mathcal E\subseteq(D^*\setminus\{0\})\times\Z_{\ge1}\) be semilinear and have finite fibers over \(\Z_{\ge1}\). There is a torsion-free group \(G\) of type \(F_\infty\) and a split epimorphism \(\pi:G\to D\) whose kernel is perfect and has no nontrivial finite quotient. Every finite-index subgroup is \(G_L=\pi^{-1}(L)\) for some finite-index \(L\le D\), and \((G_L)_{\mathrm{ab}}=L\). Under the natural identification of the character sphere of each such subgroup with \(S^{d-1}\), for \(m\ge1\) and \(R=\Z\) or a field,
\[
 S(G_L)\setminus\Sigma^m(G_L)
 = S(G_L)\setminus\Sigma^m(G_L;R)
 = \{[\pm w]:(w,q)\in\mathcal E,\ q\le m\}.
\]
For arbitrary \(L\le D\) put \(a(L)=\min\{q:(w,q)\in\mathcal E,\ w(L)=0\}\), with minimum \(\infty\) if the set is empty. If \(a(L)=\infty\), then \(G_L\) has type \(F_\infty\). Otherwise it has type \(F_{a(L)-1}\) but not type \(\FP_{a(L)}(R)\).
\end{thm}
For example, with \(b\ge1\) one can prescribe degree \(\max(b,\|w\|_1)\) for each primitive direction \(w\), by taking \(0<\|w\|_1\le q\) and \(q\ge b\). In each sign orthant the base points have \(q=b\) and \(0<\|w\|_1\le b\); the periods increase \(q\) by one and add either zero or a signed coordinate vector. Every allowed \(w\) can be built by first taking a nonzero initial vector of norm at most \(b\) and then adding these periods. The intersection of the invariants over all degrees omits exactly the rational directions. No kernel of a nonzero real character on any finite-index subgroup has type \(F_\infty\) in this example: its image in \(D\) has rank less than \(d\) and is annihilated by a nonzero integral form.

\section{Finite automaton and clique orbits}
In a semilinear component write \(p_i=(w_i,q_i)\). Necessarily \(q_0\ge1\), every period has \(q_i\ge0\), and \(q_i=0\) forces \(w_i=0\) by the finite-fiber hypothesis. For each nonzero period and each base point choose a word \(U_i\) of length \(q_i\) and total letter weight \(w_i\): use \(w_i\) once and zero for the other weights. The union of the languages \(U_0U_1^*\cdots U_s^*\), restricted to lengths at least two, has a finite automaton \(\mathcal A\) whose transitions carry weights in \(D^*\). Choose a single initial state and no empty transitions. The accepted length--weight pairs are precisely \((q,w)\) from the portion of \(\mathcal E\) with \(q\ge2\).

Let \(X\) be the dyadic rationals in \((0,1)\), with the natural action of Thompson's group \(F\). For finite \(S\subset X\), the pointwise stabilizer \(F_S\) is a product of \(|S|+1\) copies of \(F\), and \(F\) acts transitively on increasing tuples of a prescribed length. To see the transitivity, choose dyadic subdivisions in corresponding complementary intervals and bisect pieces until the counts agree. Put \(M=\Z^{(X)}\) and \(W=M\rtimes F\). The groups
\[
 W_S=\Z^{(X\setminus S)}\rtimes F_S
\]
have type \(F_\infty\): the clique criterion of \cite[Lemma~3.1]{YYZ}, applied to the complete graph on \(X\setminus S\), uses the finitely many orbits determined by the numbers of points in the complementary intervals, and the stabilizers that fix finitely many further points. Here \(F\) is of type \(F_\infty\) by \cite{BG}.

Build a graph \(\Gamma\) with vertices given by an arrow \(x\to y\) on distinct points of \(X\), an allowed transition of \(\mathcal A\), and an integer label. When \(x<y\), the arrow uses the transition's endpoint states. When \(x>y\), use a transition ending in an accepting state, but put the initial state at the target of the arrow. Two vertices are adjacent if their sources are distinct, their targets are distinct, at most one arrow decreases, and their states agree at every shared endpoint. A clique is a disjoint union of directed paths and at most one directed cycle. A directed cycle, read from its least point, follows an accepted word, with its single decreasing arrow last. Conversely every accepted word of length at least two gives such a cycle on a tuple of distinct points.

Let \(A_\Gamma\) be the right-angled Artin group on this graph. For \(L\le D\) form \(P_L=A_\Gamma\rtimes (W\times L)\). The \(F\) action moves the arrows' endpoints and \((u,a)\in M\times L\) adds to the label of arrow \(e:x\to y\) the integer
\[
 u(y)-u(x)+\omega_e(a).
\]
This defines compatible graph automorphisms; transitions and state constraints do not change. Put \(P=P_D\). For a clique \(C\) with endpoint set \(S\) the setwise stabilizer fixes its vertices individually, since it preserves the order on \(S\) and the sources are distinct. The stabilizer is
\[
 W_S\times\ker\bigl(\Delta_{C,L}:\Z^S\times L\longrightarrow\Z^C\bigr),
\]
where \(\Delta\) is given by the label increments. It has type \(F_\infty\), as does its intersection with the kernel of \(P_L\to L\). At any fixed clique size there are only finitely many endpoint order, incidence and transition patterns. In a pattern with no cycle all label changes can be realized by assigning the potentials \(u\) along the paths, and the stabilizer projects onto \(L\). With a cycle of weight \(w\), the single constraint on potentials is the sum of increments around the cycle. The label orbits are then \(\Z/w(L)\), and the stabilizer projects onto \(L\cap\ker w\). In particular the conclusion is unchanged by replacing a nonprimitive weight with its primitive direction.

Let \(a_2(L)\) be the first exceptional degree for the portion \(q\ge2\). The action on the contractible universal cover of the Salvetti complex and the criterion in \cite[Lemma~3.1]{YYZ} give \(F_{a_2(L)-1}\), with \(F_\infty\) if \(a_2(L)=\infty\). The universal cover is contractible also for this infinite graph, by passage through finite induced subgraphs. Passing first to \(A_\Gamma\)-coinvariants in the product of the cellular chains with the bar resolution of \(W\times L\) gives zero cellular differential: opposite Salvetti faces cancel and there are no stabilizer sign changes. Orbit decomposition and Shapiro's lemma give
\[
 H_j(P_L;R)\cong
 \bigoplus_{q=0}^j\ \bigoplus_{[C]\in (W\times L)\backslash\mathcal C_q(\Gamma)}
 H_{j-q}((W\times L)_C;R).
\]
This is the splitting of \cite[Lemma~3.2]{YYZ}; equivalently, the cellular complex and bar resolution, tensored over the coefficient ring with the diagonal action, give a free resolution before taking those coinvariants. If \(a_2(L)<\infty\), append disjoint increasing arrows to a least exceptional cycle to obtain infinitely many orbits of \(j\)-cliques for every \(j\ge a_2(L)\), varying the cycle label sum. Their \(H_0\) summands show that \(H_j(P_L;R)\) is not finitely generated over \(R\).

\section{Amalgamation and the character sphere}
Take Higman's group \(J\), which is torsion-free and perfect, has a finite classifying space, and has no nontrivial finite quotient \cite{LS}. If \(J\) is generated by the usual four generators, perfectness follows already from its defining conjugation relations. Put \(B=J\times J\) and fix \(z=(c,c^{-1})\) for \(1\ne c\in J\).
The split copy of \(D\) in \(P\), a finite generating set of \(F\), one lamp, and one zero-label arrow per vertex orbit generate \(P\). All selected \(g\) outside \(D\) have infinite order (omit identity generators). Each commutes with a splitting \(s_g:D\to P\): use the standard splitting for \(F\) and the lamp, and for an arrow \(x\to y\) use the compensating potential \(-\omega_e(a)\delta_y\). The subgroup \(\langle g\rangle s_g(D)\) is a direct product, since \(g\) lies in the kernel.

Let \(G\) be the star amalgam with central group \(P\). For each such \(g\) attach \(B\times D\) along \(\Z\times D\) using \((n,a)\mapsto g^n s_g(a)\) and \((n,a)\mapsto(z^n,a)\). For each \((w,1)\in\mathcal E\) attach \(J\times D_w\) along \(D_w=\ker w\) using the standard splitting on the central side. The resulting map to \(D\) splits. The amalgam is torsion-free and of type \(F_\infty\) by the graph-of-spaces construction. Killing the \(J\) factors kills all \(g\) and leaves exactly \(D\). Thus \(\ker\pi\) is generated by conjugates of these \(J\) factors; it is perfect and admits no nontrivial finite quotient. Any finite permutation action of \(G\) factors through \(D\). The same description of the kernel yields \((G_L)_{\mathrm{ab}}=L\) even for arbitrary \(L\).

The central vertex stabilizer for \(G_L\) is \(P_L\) with a single vertex orbit. The first kind of edge and leaf each has one orbit, and the second kind for \(w\) has orbits indexed by \(D/(L+D_w)\); stabilizers are of the indicated product types with the lattice restricted to \(L\). If \(a(L)>1\), the quotient tree is finite, with leaf and edge stabilizers of type \(F_\infty\). The central finiteness bound proves the required type \(F_{a(L)-1}\). If \(2\le a(L)<\infty\), Mayer--Vietoris shows that the kernel of \(H_{a(L)}(P_L;R)\to H_{a(L)}(G_L;R)\) is finitely generated: first-kind edge homology is finitely generated, and each second-kind edge maps injectively into its own leaf, with the product projection as left inverse. This prevents second-kind edges from contributing to the kernel in the central summand. The infinite sum above rules out \(\FP_{a(L)}(R)\).
If \(a(L)=1\), choose a second-kind leaf with \(w(L)=0\). Sending \(P\) to \(\Z\) via the primitive form in direction \(w\), retaining just that \(J\) factor, gives a map \(G\to\Z*J\); the first-kind \(J\) factors and the other second-kind \(J\)'s are killed. The image of \(G_L\) is the kernel of \(\Z*J\to\Z\), since it contains the conjugates of \(J\) by lifts of all integers under the primitive form. This is an infinitely generated free product. Type \(\FP_1(R)\) for the indicated nonzero rings implies finite generation, so this also gives the stated bound.

Use a finite-index \(L\) and a nonzero character \(\chi\) on \(L\). If \(\chi\) is not parallel to any \(w\) with \(q\le m\), its restriction to each stabilizer of a clique of size at most \(m\) is nonzero: the image is either \(L\) or a lattice spanning \(\ker_\mathbb R w\). By the kernel criterion its restriction has invariant membership in all degrees. The action criterion \cite[Theorems~2.1 and 3.2]{MMV} on the Salvetti cover then applies, and the same argument on the Bass--Serre tree applies to \(G_L\), using the length-one exceptions to test the second-kind stabilizers. For homological coefficients, in either action let \(U^+=\{u:\chi(u)\ge0\}\) and similarly \(T^+\) in a stabilizer \(T\). If \(\chi|_T\ne0\), each coset intersects \(U^+\) in a directed union of translates of \(T^+\), so \(R[U^+]\) is flat as a right \(R[T^+]\)-module. Induced stabilizer resolutions then give type \(\FP_{m-q}\) of each cellular permutation module in degree \(q\le m\). The augmented cellular chain complex is exact; the short exact sequence finiteness criterion gives \(\FP_m\) of the trivial module. This reasoning does not assume characters are discrete.

Finally, if \(\chi\) is parallel to an exceptional \(w\), its kernel is \(G_{L\cap\ker w}\). The cyclic quotient kernel criterion rules out at least one sign of \(\chi\) in each invariant. The signs are exchanged by an automorphism: negate the lamps, the lattice and the arrow labels, fixing \(F\). Extend across first-kind leaves by negating their lattice and swapping the two factors of \(B\) for the lamp leaf, and across second-kind leaves by negating the lattice. The action and embeddings are respected, and every \(G_L\) is preserved. Thus both signs are excluded. This completes the proof of Theorem~\ref{main}.

\noindent AI tools used: ChatGPT
\end{document}